\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdfauthor={Kunal Tyagi},pdftitle={Neural prediction on arbitrary distributions},
pdfsubject={Effective dimension and minimax log loss}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cF}{\mathcal F}
\newcommand{\kl}{\mathrm{KL}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\T}{\mathsf T}

\newcommand{\ud}{\mathrm{d}}

\newcommand{\ang}[1]{\langle #1\rangle}

\begin{document}

\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Neural prediction on arbitrary distributions\par}
\vspace{.5em}
{\large Effective dimension and minimax log loss for a new observation\par}
\vspace{.5em}
{\small Kunal Tyagi\quad\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}\quad 1 January 2027}
\end{center}
\begin{abstract}
Fix the input dimension and bounds on the weights. We characterize the minimax expected excess binary log loss of predicting a fresh observation after $n$ independent examples, for every input distribution on the cube. For shallow tanh networks with unrestricted width and residual tanh networks with bounded total step, the answer up to constants is $d_n/n$. Here $d_n$ is the effective dimension of an explicit kernel at regularization $1/n$. The comparison holds with or without correct specification and requires no density or eigenvalue decay assumption. A single dictionary of legal hidden rows already gives the lower bound. We prove that changing the kernel scale preserves effective dimension and that moving the eigenvalue threshold by any fixed power of $d_n$ preserves a constant fraction of the active directions. A determinantal sampling argument and a harmonic representation then recover these directions using bounded real neural features. An unlabeled statistic estimates $d_n$ consistently for every fixed marginal, and a one-pass learner attains the unrestricted rate in polylogarithmic bit space and time per observation.
\end{abstract}

\section{The information needed for one more label}

Suppose the input always equals the same point. The minimax cost of predicting all $n$ labels sequentially against a fitted constant grows logarithmically in $n$. After those observations, however, the excess cost of predicting just one more independent label is of order $1/n$. Dividing the cumulative price by $n$ misses the answer even in this simple case.

The distinction matters on general distributions because different directions become statistically visible at different sample sizes. The cumulative price of bounded tanh networks on a fixed design is governed by a log determinant, or its leading terms when size is limited \cite{af}. In the independent experiment we obtain a related but different law. If $K$ is the population operator defined in \eqref{eq:defdim} at scale one, the quantity governing a fresh prediction at unrestricted size is
\[
 \frac{d_n}{n}
 =\left.\frac{\ud}{\ud t}\sum_{j\ge1}\log(1+t\lambda_j(K))\right|_{t=n}
 =\sum_{j\ge1}\frac{\lambda_j(K)}{1+n\lambda_j(K)} .
\]
The equality is elementary by summability. Establishing that the same quantity controls the learning problem requires both directions of a statistical comparison. A cumulative comparison up to constant factors gives no such derivative comparison. For example, the increasing sequence $\lfloor\log_2 n\rfloor+1$ has logarithmic order, yet its increments vanish except at powers of two. The statistical argument below is independent of the companion result.

The answer ranges from order $1/n$ at a point to order $(\log n)^p/n$ on a fixed product distribution in input dimension $p$. It applies also to measures supported on curves, measures with atoms and arbitrarily uneven mixtures. The learner needs no access to the input law. Its implementation may output probabilities outside the neural family. The converse already holds for a well-specified neural conditional distribution.

\smallhead{Earlier work.}
Effective dimension and leverage play a central role in kernel and regularized regression \cite{zhang,forster,ajcap,ajag}. Lower bounds for neural ridge combinations \cite{barron}, metric entropy of shallow networks \cite{siegel}, analyticity under coefficient constraints \cite{attali} and minimax characterization under star-shaped constraints for regression \cite{neykov} offer related perspectives. An embedding into an analytic Hilbert ball gives a direct upper route. Its reverse is delicate because the readout budget imposes an absolute convex hull of real activations. A lower bound on a surrounding ellipsoid could involve functions inaccessible to the network.

\smallhead{How the converse works.}
Section~\ref{sec:scale} proves stability of effective dimension by shifting monomials. Section~\ref{sec:upper} gives an estimator and the finite-bit implementation. In Section~\ref{sec:responses} we sample interpolation sites by a determinant and use them to bound the degrees carrying regularized leverage. This controls derivatives of a neural response at a cost polynomial in $d_n$, even when $\log n$ is much larger. In Section~\ref{sec:recover} an inversion of the partial fractions of tanh and the Poisson formula on an auxiliary sphere isolate weighted monomials after a change of coordinates. The scale estimates show that enough of these directions survive. Finally, Section~\ref{sec:lower} selects one fixed dictionary and tests neighboring label distributions inside its actual span.

\section{Predicting a new label}\label{sec:model}

Fix integers $p,n\ge1$ and constants $A,L>0$. Let $P$ be any Borel probability on $[-1,1]^p$. A measurable $\eta$ with values in $[0,1]$ specifies a joint law by drawing $X\sim P$ and $Y\mid X\sim\operatorname{Bernoulli}(\eta(X))$. The training sample $S$ consists of $n$ independent pairs from this law. Write
\[
 {\cal L}_\eta(q)=\E[-Y\log q(X)-(1-Y)\log(1-q(X))]
\]
for the risk of a probability function $q$ on an independent pair, in nats, with the usual extended-value conventions. Put $\sigma(v)=(1+e^{-v})^{-1}$. Given a class $\cF$ of real logits, define
\[
 \mathfrak R_n(\cF,P)
 =\inf_{\widehat q}\sup_\eta
 \left\{\E_S {\cal L}_\eta(\widehat q_S)
             -\inf_{f\in\cF}{\cal L}_\eta(\sigma\circ f)\right\}.
\]
For $\mathfrak R_n^{\rm true}(\cF,P)$ restrict the supremum to $\eta=\sigma\circ f$ almost everywhere for some $f\in\cF$. The learner may use $P$ and any jointly measurable predictor. Our estimators need no knowledge of $P$. They can output probabilities outside the comparator family.

\smallhead{Neural classes.}
We use the budgets in \cite{af}. A legal hidden row is $r(x)=\tanh(b+v^\T x)$ with $|b|+\nm v_1\le L$. The shallow class $\mathcal S_w$ consists of $\sum_{j=1}^w a_jr_j$ with $\sum_j|a_j|\le A$. The residual class $\mathcal D_w$ starts each observation at $z_0=(x,0)\in\R^{p+1}$ and outputs the last coordinate after $w$ updates
\[
 z_j=z_{j-1}+u_j\tanh(B_jz_{j-1}+c_j),\qquad
 u_j\ge0,\quad \sum_j u_j\le A,\quad
 \max_i\left(|c_{ji}|+\sum_k |(B_j)_{ik}|\right)\le L.
\]
The activation acts coordinatewise. Leaving the input unchanged, taking $u_j=|a_j|$ and absorbing the sign of $a_j$ into the last row shows $\mathcal S_w\subseteq\mathcal D_w$. Subscript $\infty$ denotes a union over finite sizes. Let $\mathcal D_{\rm all}$ also permit arbitrary finite state dimension at least $p+1$, with zero padding and the same budgets. All logits have absolute value at most $A$.

\smallhead{The operator.}
Let $K_a$ denote the integral operator on $L^2(P)$ with kernel $k_a$ and set
\begin{equation}\label{eq:defdim}
 k_a(x,x')=\prod_{j=1}^p(1-e^{-a}x_jx'_j)^{-1},\qquad
 D_a(t)=\tr\big[tK_a(I+tK_a)^{-1}\big],\qquad d_n=D_1(n)
\end{equation}
for $a,t>0$. The monomial expansion below gives a positive trace-class operator. Constants $c,C$ may change between uses and depend only on $p,A,L$ and any explicitly fixed auxiliary scales.

\begin{theorem}[Expected excess on each marginal]\label{t:main}
For $\cF\in\{\mathcal S_\infty,\mathcal D_\infty,\mathcal D_{\rm all}\}$,
\[
 \mathfrak R_n^{\rm true}(\cF,P)\asymp \mathfrak R_n(\cF,P)
 \asymp d_n/n .
\]
For $\cF\in\{\mathcal S_w,\mathcal D_w\}$ and every finite $w\ge1$,
\[
 \frac{c\min(w,d_n)}n
 \le \mathfrak R_n^{\rm true}(\cF,P)
 \le \mathfrak R_n(\cF,P)
 \le \frac{C\min\{w\log(2n),d_n\}}n .
\]
The comparisons hold uniformly in $n,w,P$. One learner can attain the upper comparisons simultaneously.
\end{theorem}

For a specified dictionary $U$ of at most $w$ legal rows let $\mathcal S(U)$ vary only the readout under the same budget. Each learner in the next statement knows its dictionary.
\begin{theorem}[Most demanding known dictionary]\label{t:dict}
For every $w\ge1$,
\[
 \sup_{|U|\le w}\mathfrak R_n^{\rm true}(\mathcal S(U),P)
 \asymp \sup_{|U|\le w}\mathfrak R_n(\mathcal S(U),P)
 \asymp \frac{\min(w,d_n)}n .
\]
\end{theorem}
The lower bound uses one $U$ chosen for $P,n,w$ before observing any data. The statement allows other dictionaries to have much lower complexity. The exact finite-width rate with trainable rows when $w\ll d_n$ remains open here.

\smallhead{Where the proof needs precision.}
The upper bound embeds all logits in a single bounded Hilbert ball. A converse for that larger ball would leave the neural lower bound unresolved. We will instead find a subspace of dimension proportional to $d_n$ where legal rows have large directional responses. A determinant maximization then produces a dictionary whose \emph{actual span} contains a suitable ball of legal logits. The next section explains why polynomial losses in $d_n$ in this construction are affordable even when $d_n$ grows much more slowly than $\log n$.
\section{The scale and sample size derivatives}\label{sec:scale}

Use multi-indices $h\in\mathbb N_0^p$, with $|h|=\sum_jh_j$ and $x^h=\prod_jx_j^{h_j}$. Let $J_a$ send the coefficient basis vector $e_h$ of $\ell^2(\mathbb N_0^p)$ to $e^{-a|h|/2}x^h$ in $L^2(P)$. It is Hilbert--Schmidt, since $\sum_h e^{-a|h|}=(1-e^{-a})^{-p}$. Then $K_a=J_aJ_a^*$. Write
\[
 M=tJ_a^*J_a,\qquad H=M(I+M)^{-1},\qquad N e_h=|h|e_h .
\]
In particular $\tr H=D_a(t)$. All estimates in the next lemma apply unchanged to a subprobability on the cube.

\begin{lemma}[Uniform comparison]\label{l:scale}
For $0<a\le b$ one has
\begin{equation}\label{eq:sc}
 D_b(t)\le D_a(t)\le
 \left(\frac{e^b-1}{e^a-1}\right)^p D_b(t).
\end{equation}
With $q=p/(p+1)$,
\begin{equation}\label{eq:slope}
 \partial_{\log t}D_a(t)=\tr H(I-H)\le C_{a,p}D_a(t)^q .
\end{equation}
\end{lemma}

\begin{proof}
Differentiating the resolvent gives the identity in \eqref{eq:slope} and
\[
 -\partial_a D_a(t)=t\tr\{J_a N J_a^*(I+tK_a)^{-2}\}
                 =\tr N H(I-H).
\]
Indeed $K'_a=-J_aNJ_a^*$ and $tJ_a^*(I+tK_a)^{-2}J_a=M(I+M)^{-2}$. Every fixed degree moment of the squared column norms is summable locally uniformly in $a>0$, justifying trace differentiation.

For the isometric shift $S_j e_h=e_{h+\mathbf e_j}$ in coordinate $j$, multiplication by $x_j$ gives $S_j^* M S_j\preceq e^{-a}M$. For $V\succcurlyeq I$, $S_j^*V^{-1}S_j\succcurlyeq(S_j^*VS_j)^{-1}$, as follows by restricting the supremum in $\ang{u,V^{-1}u}=\sup_v(2\ang{u,v}-\ang{v,Vv})$ to the shift range for $u$ in that range. Applying this to $I+M$ yields
\[
 S_j^* H S_j\preceq e^{-a}M(I+e^{-a}M)^{-1},\qquad
 H-S_j^* H S_j\succcurlyeq(1-e^{-a})H(I-H),
\]
where the second step compares scalar functions of $M$. Weight the diagonal by $h_j$ and sum. The left side telescopes to $\sum_{h_j\ge1} H_{hh}\le D_a(t)$, with vanishing boundary by $H_{hh}\le t e^{-a|h|}$. Summing over $j$ gives
\[
 0\le -\partial_aD_a(t)\le p D_a(t)/(1-e^{-a}).
\]
Integration proves \eqref{eq:sc}. For \eqref{eq:slope}, the diagonal of $H(I-H)$ through degree $s$ sums to at most $C_p(1+s)^p$. The remaining sum is at most $C_{a,p}D_a(t)/s$ by the bound just proved. Use $s=D_a(t)^{1/(p+1)}$ for $D_a(t)\ge1$, and $\tr H(I-H)\le D_a(t)$ otherwise.
\end{proof}

Write $D=1+d_n$. For any fixed $r>0$, integrating \eqref{eq:slope} over an interval of length $r\log D$ shows that
\begin{equation}\label{eq:pay}
 D_1(n/D^r)\ge d_n-C_p r\,d_n^q\log D=d_n-o(d_n)
 \qquad(d_n\to\infty).
\end{equation}
Also, the number of eigenvalues of $tK_a$ at least one differs from $D_a(t)$ by at most $2\tr H(I-H)$, by the scalar inequality $|\ind_{\{s\ge1\}}-s/(1+s)|\le 2s/(1+s)^2$. Thus many eigenvalues exceed even the increased threshold $D^r/n$.

\smallhead{Extremes.}
The constant monomial gives $d_n\ge n/(1+n)$. For a point mass $d_n\le1$. Uniformly, $d_n\le C_p\log^p(2n)$ by keeping degrees through $\lceil4\log(2n)\rceil$. The retained rank is $O_p(\log^p(2n))$ and the omitted trace times $n$ is bounded, using $e^{-|h|}\le e^{-s/2} e^{-|h|/2}$ past degree $s$. These bounds add by splitting the numerator in the trace and bounding the inverse by the inverse for each summand separately.

This upper order is attained by one fixed marginal, the product arcsine law. Indeed, the $m^p$ products of Chebyshev polynomials $T_j(\cos\theta)=\cos(j\theta)$ of coordinate degrees below $m$ are orthogonal with squared norms at least $2^{-p}$. The sum of absolute polynomial coefficients of each product is at most $3^{pm}$ by the three-term recurrence. For $y\in L^2(P)$,
\begin{equation}\label{eq:mon}
 |\ang{y,x^h}|\le e^{a|h|/2}\ang{y,K_a y}^{1/2}.
\end{equation}
Thus the sum of the outer products of these functions is at most $m^p(3\sqrt e)^{2pm}K_1$ in operator order. Taking $m=\lfloor c_p\log n\rfloor$ for small $c_p>0$ gives $m^p$ eigenvalues of $nK_1$ at least one for large $n$.

\subsection{Reading the dimension from unlabeled data}

Let $G=(k_1(X_i,X_j))_{i,j\le n}$ and $\widehat d_n=\tr G(I+G)^{-1}$. Empirical effective dimension has been studied for regularized estimation \cite{ajcap}. Here the regularization on the sample \emph{average} covariance is exactly $1/n$.

\begin{proposition}\label{p:observe}
With $B=(1-e^{-1})^{-p}$ and $q=p/(p+1)$,
\[
 \frac{d_n}{1+B}\le\E\widehat d_n\le d_n,\qquad
 d_n-\E\widehat d_n\le C_p d_n^q,\qquad
 \operatorname{Var}(\widehat d_n)\le C_p d_n^q .
\]
For every fixed $P$, $\widehat d_n/d_n\to1$ almost surely on a common infinite sample.
\end{proposition}

\begin{proof}
Write $\phi(x)=(e^{-|h|/2}x^h)_h$, $\phi_i=\phi(X_i)$, $C_0=\E\phi_i\phi_i^*$, $T=\sum_i\phi_i\phi_i^*$ and $A_0=n C_0$. Set $V=I+T$, $W=I+A_0$, $V_i=V-\phi_i\phi_i^*$ and $\Delta=T-A_0$. The nonzero spectra of $T$ and $G$ agree. For $\alpha_i=\ang{\phi_i,V_i^{-1}\phi_i}\le B$, the $i$th contribution to $\widehat d_n$ is $\ell_i=\ang{\phi_i,V^{-1}\phi_i}=\alpha_i/(1+\alpha_i)$. Independence and inverse Jensen, which follows from the same variational identity as above, give
\[
 \E\widehat d_n\ge\frac{n}{1+B}\tr C_0(I+(n-1)C_0)^{-1}\ge d_n/(1+B).
\]
Expand $V^{-1}-W^{-1}=-W^{-1}\Delta W^{-1}+W^{-1}\Delta V^{-1}\Delta W^{-1}$. These differences are trace class. Taking expected traces gives
\[
 0\le d_n-\E\widehat d_n\le\tr(W^{-2}\E\Delta^2)
 \le B\tr A_0(I+A_0)^{-2},
\]
since $\E\Delta^2=n(\E[(\phi_i\phi_i^*)^2]-C_0^2)\preceq B A_0$. Apply \eqref{eq:slope}.

Deleting observation $i$ decreases $\widehat d_n$ by
\[
 \delta_i=\tr(V_i^{-1}-V^{-1})
 =\frac{\ang{\phi_i,V_i^{-2}\phi_i}}{1+\alpha_i}
 =\frac{\ang{\phi_i,V^{-2}\phi_i}}{1-\ell_i}.
\]
The first fraction gives $0\le\delta_i\le\ell_i\le1$. The second gives $\sum_i\delta_i\le(1+B)\tr T(I+T)^{-2}$. Efron--Stein bounds the variance by $\E\sum_i\delta_i^2$, using the deleted statistic as a function of all variables except $X_i$. Apply \eqref{eq:slope} to the empirical measure, then Jensen's inequality.

The kernel has full rank on any finite set of distinct sites because polynomials interpolate them. For finite support both dimensions therefore converge to its size almost surely, as every count tends to infinity. For infinite support, continuous polynomials interpolating any finite set of support points are linearly independent also in $L^2(P)$, choosing the cardinal basis. Hence $d_n\to\infty$. For fixed $\eps>0$ take deterministic first crossings of $(1+\eps)^j$ by $d_n$. Relative biases vanish and relative variance bounds are summable along these crossings. Chebyshev's inequality and Borel--Cantelli give ratio convergence there. Both dimensions are nondecreasing, and $d_{n+1}\le(1+1/n)d_n$. Interpolating and taking $\eps\downarrow0$ through a countable sequence proves the claim.
\end{proof}

The expectation and variance estimates give relative consistency in probability even for changing marginals if $d_n\to\infty$. The latter proviso matters. Give one of two fixed distinct points mass $1/n$. The sample misses this site with probability tending to $e^{-1}$ and then $\widehat d_n\to1$. The smaller eigenvalue of $n C_0$ on the two-dimensional span tends to the squared norm of the rare feature orthogonal to the common one, by taking the determinant divided by the larger eigenvalue. This is positive, so $d_n$ has limit strictly above one.
\section{Upper bounds without the marginal}\label{sec:upper}

\subsection{Local Hilbert balls}

The common budgets control the complex continuation of every logit in $\mathcal D_{\rm all}$. On $|\operatorname{Im}v|\le\pi/4$ one has $|\tanh v|\le1$ and $|\tanh'v|\le2$. Comparing with the real axis gives $|\operatorname{Im}\tanh v|\le2|\operatorname{Im}v|$. In each residual update the imaginary sup norm therefore grows by a factor at most $1+2Lu_j$ whenever the arguments lie in this strip. An initial imaginary sup norm below $\pi e^{-2LA}/(8L)$ ensures this by induction. Every coordinate changes in modulus by at most $A$ in total. In particular the output is holomorphic and bounded by $A$ throughout this fixed tube, independently of state size and depth.

Partition the cube into a fixed number of boxes of side $2\eps$, using reciprocal integral $\eps$ sufficiently small and assigning boundary ties deterministically. On each box centered at $s$, put $u=(x-s)/\eps$. All $|u_j|\le4$ in the complex polydisc give points in the tube. By Cauchy's estimate each Taylor coefficient of a logit in $u$ has modulus at most $A4^{-|h|}$. On each box take features $2^{-|h|}u^h$ and use a separate coefficient space for each box, so the kernel is zero across boxes. This is the local kernel of scale $\log 4$. The squared coefficient norm on each box is bounded by $A^2\sum_h 4^{-|h|}$. Use the product of the separate balls of radius $R$ on each box, where $R$ is any fixed rational upper bound on $A(4/3)^{p/2}$. This is a closed convex constraint. Each observation uses only its own box. The features also have uniformly bounded norm.

Denote the resulting operator by $K_{\rm loc}$. We claim
\begin{equation}\label{eq:loc}
 \tr tK_{\rm loc}(I+tK_{\rm loc})^{-1}\le C D_1(t).
\end{equation}
On each box use the restricted measure without normalizing its mass. In the original variables the polynomial $u^h$ has degree $|h|$ and absolute coefficient sum at most $(2/\eps)^{|h|}$. By \eqref{eq:mon}, for $b$ so large that $e^{-b}(2\sqrt e/\eps)^2<1$, the local kernel of scale $b$ is dominated in operator order by a constant times the compression of $K_1$ to the box. Use \eqref{eq:sc} on the rescaled measure to pass from $b$ to $\log 4$. The eigenvalues of the compression are bounded by the corresponding original eigenvalues by the min--max principle. Multiplying a positive operator by $C$ increases effective dimension by a factor of at most $\max(1,C)$. Summing over the fixed boxes proves \eqref{eq:loc}.

\smallhead{Dependence on the budgets.}
Choose the largest dyadic $\eps$ below $\min(1/8,\pi e^{-2LA}/(32L))$. There are $\eps^{-p}$ boxes. The inverse curvature is at most $4\exp(R(4/3)^{p/2})$ independently of that count. The scale comparison in \eqref{eq:loc} still contributes a constant depending on $p$ and $\eps$. For shallow logits alone the same argument needs only $4L\eps<\pi/8$ because each preactivation is affine. This removes the exponential depth factor from the chart count. The lower bound uses a sufficiently small real row scale, a separate interpolation loss and the readout budget. These estimates give no matching dependence on the budgets.

\subsection{Deleting one observation}

In the feature space minimize the \emph{sum} of logistic losses plus $\nm\theta^2/2$ on this product of balls. Write $\phi_i$ for the local feature vector and $\ell_i(\theta)=\log(1+\exp\ang{\theta,\phi_i})-Y_i\ang{\theta,\phi_i}$. The minimizer exists by reduction to the span of the observations and is unique by strong convexity. It is measurable, for the first member of a fixed countable dense subset of the ball within $1/j$ of the infimum is measurable and converges in norm to the minimizer. All logits lie in $[-R(4/3)^{p/2},R(4/3)^{p/2}]$ since only one coefficient block enters each prediction. Let $\gamma>0$ be a common lower bound on $\sigma'$ there.

We give the regularized stability argument in the form needed here, following the link between ridge leverage and stability in \cite{ajag}. For $N_0=n+1$ independent observations write $\theta$ for the full optimizer, $\theta_{-i}$ for the deleted optimizer with the same penalty, $v_i=\theta_{-i}-\theta$ and $V=I+\gamma\sum_i\phi_i\phi_i^*$. With $J$ the full objective,
\[
 \tfrac12\nm{v_i}_V^2
 \le J(\theta_{-i})-J(\theta)
 \le \ell_i(\theta_{-i})-\ell_i(\theta)
 \le \nm{\phi_i}_{V^{-1}}\nm{v_i}_V .
\]
The first inequality uses the nonnegative constrained directional derivative at $\theta$ and the Hessian bound. The second uses optimality after deletion and the last uses scalar Lipschitz continuity. Thus the sum of loss increments is at most $2\sum_i\nm{\phi_i}_{V^{-1}}^2$, equal to $2/\gamma$ times the effective dimension of the empirical feature sum at scale $\gamma$. By inverse Jensen on that sum and summing nonnegative diagonal entries, its expected effective dimension is bounded by the population counterpart at $\gamma N_0$. By \eqref{eq:loc} this is at most $C d_n$.

Exchangeability identifies the expected average deleted loss with the risk after $n$ observations. The full optimizer pays at most the empirical loss of any comparator plus $N_{\rm box}R^2/2$, where $N_{\rm box}$ is the number of boxes. Dividing by $N_0$ proves the claimed upper bound since $d_n\ge1/2$. For a known dictionary $U$, the same proof in readout space on the $\ell^1$ ball uses $\nm\theta_2\le A$, curvature at least $\sigma'(A)$ and empirical rank at most $w$. It gives the additional bound $Cw/n$.

\smallhead{Unknown width.}
For $w\le n$, cover the legal parameters by a coordinate grid of mesh $1/(nw)$, keeping one legal representative per occupied cell. There are at most $\exp(Cw\log(2n))$ representatives. The uniform logit error is $O(1/n)$. Indeed the state norm in the sup metric is at most $1+A$, the same-input one-step perturbation is $O(1/(nw))$ for fixed state dimension, and the accumulated amplification is at most $\prod_j(1+Lu_j)\le e^{LA}$. The shallow bound follows directly or by inclusion.

To attain both estimates without selecting by $P$, train the Hilbert estimator on $\lfloor n/2\rfloor$ observations. On the remaining samples use a sequential likelihood mixture with half its initial weight on that estimator and the rest uniform over widths $1,\ldots,n$, then uniform within each grid. Output the average of the pre-label probability functions on this second block. For any constituent of initial weight $\pi$ the product likelihood dominates $\pi$ times its product likelihood, so excess cumulative loss is at most $\log(1/\pi)$. Conditional independence at each step and convexity of loss in probability give the same population comparison in expectation after division by block length. Use $d_{\lfloor n/2\rfloor}\le d_n$ for $n\ge2$. For $w>n$ use $d_n\le n(1-e^{-1})^{-p}$. With a known dictionary instead mix the two fitted estimators with equal weights. The case $n=1$ follows from the fair coin after adjusting constants.

\subsection{One pass for the unrestricted rate}

\begin{proposition}\label{p:stream}
Using polynomial moments as in \cite{ajpass}, the $C d_n/n$ upper bound admits a one-pass implementation with $O(\log^p(2n))$ real registers during collection and the same order of arithmetic operations per observation. Terminal work and scratch space are respectively $O(\log^{3p+2}(2n))$ and $O(\log^{2p}(2n))$, allowing scalar exponential and comparisons.
\end{proposition}

\begin{proof}
Keep total degrees through $M=\lceil C\log(2n)\rceil$ in the local features $\phi$, of resulting dimension $m=O(\log^p(2n))$. The comparator truncation costs at most $1/n$ uniformly for large enough $C$, by the coefficient estimate. The covariance comparison only improves, since the discarded kernel is positive. In the deletion proof fix this same $M$ for both sample sizes.

On each box, for all local coefficients of norm at most $R$, the functions $u\mapsto\sigma(\ang{\theta,\phi(u)})$ are holomorphic and uniformly bounded for $|\operatorname{Re}u_j|\le1+\rho$, $|\operatorname{Im}u_j|\le\rho$ with a fixed $\rho>0$. Indeed the feature vector and all its first derivatives have uniformly bounded norms on $|u_j|\le3/2$ by geometric summation. Integrating from the real axis keeps the imaginary logit below $\pi/4$ for small enough $\rho$. Subdivide each box in $u$ into fixed cells $u=s'+\eps' z$ with $\eps'\le\rho/8$, $z\in[-1,1]^p$. Taylor approximation on the complex polydisc of radius four in $z$ through degree $J_0=O(\log(2n))$ gives uniform sigmoid error $O((2n)^{-5})$.

Store cell sums of $z^h$ and $Y z^h$ through degree $\max(2M,M+J_0)$. Each power uses one multiplication from a lower degree. These sums give $B=I+\sum_i\phi_i\phi_i^*$ and the label term exactly. Multiplying each feature polynomial by the sigmoid approximation and summing by the same moments gives gradients of the penalized objective within $O((2n)^{-4})$ in Euclidean norm. All polynomials are in $p$ variables. After affine substitution by binomial expansion, obtain the sigmoid Taylor polynomial by exponentiating the constant term of the negative logit, expanding the exponential in the zero-constant remainder, then inverting one plus this series by a geometric expansion. All products can be truncated at degree $J_0$ for this calculation. Naive polynomial products cost $O(m^2)$ each, the expansion uses $O(J_0)$ products, and forming $B$ from all pairs costs at most $O(m^3)$.

Fit each box independently, using its diagonal block of $B$ and its own radius constraint. The following calculation is for one such block. Summing over the fixed number of boxes preserves the budgets. On the ball the Hessian lies between $\gamma B$ and $B$. Thus a step $\theta-B^{-1}\nabla J(\theta)$ contracts distances in $B$ norm by $1-\gamma$, by integrating its derivative along segments. Projection onto the ball in this metric is nonexpansive and the constrained optimum is a fixed point. With approximate gradient $\widetilde g$, put $b=B\theta-\widetilde g$. The projected point is $(B+\lambda I)^{-1}b$, with $\lambda=0$ if feasible and otherwise chosen to give norm $R$. Bisect on $[0,1+\nm b_1/R]$, retaining the feasible endpoint. Since $B\succcurlyeq I$, the $B$ norm of the derivative in $\lambda$ is at most $\nm b_2=O(1+n)$. Hence $O(\log(2n))$ dense linear solves give error $O((2n)^{-3})$ per projection. The gradient error contributes at most its Euclidean norm. From zero the initial distance is $O(\sqrt{1+n})$ in $B$ norm, so $O(\log(2n))$ iterations give distance $O(1/n)$ and thus uniform logit error $O(1/n)$. This proves the stated real-arithmetic budgets. They give no bound on precision in bits.
\end{proof}

\smallhead{Estimating the dimension in one pass.}
The empirical statistic in Section~\ref{sec:scale} can itself be computed to additive error $1/n$ in one pass with $\log^{O_p(1)}(2n)$ bit space and bit work per row and at termination. Here the inputs are read with sufficiently many $O_p(\log(2n))$ fractional bits. Use the original global features at scale one. Truncate at total degree $M=\lceil C_p\log(2n)\rceil$. The discarded Gram matrix is positive with trace at most $n\sum_{j>M}\binom{p+j-1}{p-1}e^{-j}$, below $1/(3n)$ for large enough $C_p$. The trace of $G(I+G)^{-1}$ changes by at most the trace norm of a Gram perturbation by the resolvent identity.

Accumulate exact dyadic monomial sums through degree $2M$ on the rounded inputs. Each denominator exponent is $O_p(\log^2(2n))$. At termination form the feature covariance sum using dyadic approximations of $e^{-j/2}$ for the feature weights. The feature map is uniformly Lipschitz by summability of the squared derivative bounds. With sufficiently many guard bits the row norm errors are $O_p((2n)^{-4})$ with arbitrarily small fixed prefactor. The sum of the trace norms of the corresponding outer-product errors is then below $1/(3n)$. Evaluate the trace by exact rational inversion in the retained feature dimension, using equality of the nonzero spectra of the two Gram forms. The dimension and coefficient lengths are polylogarithmic, and determinant bounds give polynomial bit cost in these quantities. Final rounding costs at most $1/(3n)$. This estimates the empirical proxy. Its statistical error relative to $d_n$ is governed by the preceding expectation and variance bounds.

\subsection{A finite-precision version}

\begin{corollary}\label{c:bits}
Suppose each input coordinate, including the test point, can be read to $O(\log(2n))$ fractional bits using the same deterministic rounding map. For fixed $p,A,L$, the unrestricted $C d_n/n$ upper bound on the original law can be attained with $\log^{O_p(1)}(2n)$ bits of space and bit operations per observation, terminal fit and prediction.
\end{corollary}

\begin{proof}
Allow larger fixed rational budgets as needed. Take $\bar x$ on a dyadic grid with $\nm{x-\bar x}_\infty\le (2n)^{-2}$ and $\bar x$ in the cube. The logits are uniformly Lipschitz by the residual bound, so the best original comparator can be evaluated at $\bar x$ for $O(n^{-2})$ extra expected loss. There is also a direct comparison of dimensions. Write $\phi(x)=(e^{-|h|/2}x^h)_h$ as in Proposition~\ref{p:observe}. Its derivative norm is uniformly bounded by summing the geometric series with degree factors. For $C_0=\E\phi(x)\phi(x)^*$ the rounded covariance satisfies
\[
 \bar C_0\preceq 2C_0+2\E ee^*,\qquad e=\phi(\bar x)-\phi(x),\qquad \E\nm e^2=O(n^{-4}).
\]
The positive increment adds at most its trace times $n$ to effective dimension by the resolvent derivative. Rescaling $C_0$ by two costs at most a factor of two. The rounded experiment thus has effective dimension at most $2d_n+O(1)$, including on distributions with mass on cell boundaries.

Use dyadic box widths in the construction of Proposition~\ref{p:stream}, a fixed rational radius and the same $M$. To simplify the bit analysis, increase the number of stored moments. On the fixed real logit interval approximate the sigmoid by a dyadic polynomial of degree $O(\log^2(2n))$ to error $(2n)^{-6}$. Taylor-expand the exponential and approximate the reciprocal by a geometric series on a fixed positive interval with slack. Both need degree $O(\log(2n))$ before composition. Fixed guard bits plus logarithmic precision for summing coefficients suffice on rescaling the argument to $[-1,1]$. This gives polynomial bit length in $\log(2n)$. After substitution of the degree-$M$ logit and multiplication by a feature, each approximate gradient coordinate is a polynomial of degree $O(\log^3(2n))$ in local inputs. Store exact local dyadic moments and labeled moments through this degree. Each common denominator exponent is $O(\log^4(2n))$, and fixed $p$ keeps their count polylogarithmic. Generating the powers and adding them has polylogarithmic bit cost. The gradient norm error is at most $C n(2n)^{-6}$ by the feature norm bound.

Keep the iterates on a dyadic grid as follows. For a dyadic current iterate the approximate gradient can be computed exactly by dense polynomial arithmetic. Degrees are polylogarithmic, and coefficient bit lengths remain polylogarithmic by using a common denominator raised to at most the degree of the sigmoid polynomial and the coefficient sum bound for products. The matrix $B$ is exact. During bisection solve rational linear systems exactly and compare squared norms to $R^2$. Clearing denominators and bounding the sizes of minors by Hadamard's inequality gives polynomial bit lengths in the dimension and input length. Use a power of two above the bisection upper bound. The previous error bound allows $O(\log(2n))$ steps. Round the feasible solution coordinatewise toward zero at mesh at most $(2n)^{-6}$. It remains feasible and the extra $B$-norm error is at most $(2n)^{-6}\sqrt{m\nm B_{\op}}=O((2n)^{-3})$. This resets coefficient lengths before every new gradient. The same contraction proof applies separately to each box. Computing the final sigmoid to $O(n^{-2})$ error adds $O(n^{-2})$ in loss since all probabilities are uniformly interior. This proves the claim with the larger polylogarithmic exponent.
\end{proof}

\section{Differentiating responses of bounded hidden rows}\label{sec:responses}

For real $y\in L^2(P)$ put
\[
 N_a(y)=\ang{y,K_a y}^{1/2},\quad
 m(y)=\sup_{|b|+\nm v_1\le L}|\ang{y,\tanh(b+v^\T x)}|,\quad
 F(y)=m(y)+\nm y_{L^2(P)}/\sqrt n .
\]
The test function $y$ is unrelated to a data label. We will bound derivatives in the row parameters by $C D^C F(y)$, where $D=1+d_n$. A bound polynomial in $\log n$ instead of $D$ would be inadequate in \eqref{eq:pay} for some marginals.

\subsection{The degrees carrying leverage}

\begin{lemma}\label{l:tail}
At $a=1$, $t=n$, let $\ell_h=H_{hh}$ in the notation of Section~\ref{sec:scale}. For a sufficiently large $C_p$ and $R_0=\lceil C_pD\log(2D)\rceil$,
\[
 \sum_{|h|>R_0}\ell_h\le1/4 .
\]
\end{lemma}

\begin{proof}
First keep only indices with each coordinate at most an integer $M_0$. Use the following determinantal sampling identity, related to regularized leverage sampling \cite{ajdpp}. For a list of $k$ points let $X$ have one row $(e^{-|h|/2}x^h)_h$ per point, using these truncated indices. Sample the list with density proportional to $n^k\det(XX^\T)/k!$ relative to $P^k$, summed over all $k\ge0$ including the empty list of weight one. If $C_0$ is the truncated population second moment of the row, the normalizer is $\det(I+nC_0)$. Indeed Cauchy--Binet expands the determinant into squared column minors. Expanding both permutations in a squared minor and integrating each row independently gives $k!$ times the corresponding principal minor of $C_0$. This proof allows atoms of $P$ and singular $C_0$.

Replacing $n$ by $zn$ in the normalizer gives the probability generating function after division by the original normalizer. Thus $k$ is distributed as a sum of independent Bernoulli variables of means $n\lambda_i/(1+n\lambda_i)$ for the eigenvalues of $C_0$. By monotonicity under truncation,
$\E k^2\le d_n^2+d_n$.
For the column $v_h$ of $X$ the expectation of
\[
 L_h=v_h^\T(XX^\T)^{-1}v_h
\]
is the truncated $\ell_h$. To see this, rescale that column by $\sqrt{1+s}$ and differentiate the log normalizer at zero. On the sampling side this gives $\E L_h$, since singular matrices have zero weight and remain singular under invertible column scaling. On the population side, $C_0$ is multiplied on both sides by the diagonal rescaling. The two derivative factors of $1/2$ give exactly the indicated diagonal of $nC_0(I+nC_0)^{-1}$. On the empty sample take $L_h=0$. Always $\sum_h L_h=k$.

For a nonsingular sample with $1\le k\le M_0$, each monomial has a representation on the sampled sites by a polynomial with coordinate degrees below $k$. Interpolate $u^a$ separately on each list of distinct observed coordinates, ignoring ties. The order-$j$ divided difference is at most $\binom aj$ in absolute value by the derivative formula, and the Newton product has absolute coefficient sum at most $2^j$. Taking products in all coordinates gives coefficient sum at most $[k2^k(1+|h|)^k]^p$. After weighting, $v_h$ is a linear combination of the low-degree columns with coefficient norm at most
\[
 e^{-|h|/2+pk/2}\,[k2^k(1+|h|)^k]^p .
\]
The squared minimum coefficient norm among all representations by columns of $X$ equals $L_h$, by the minimum-norm solution $X^\T(XX^\T)^{-1}v_h$. Consequently
\[
 \sum_{|h|>R_0}L_h\le \exp\{C'_p k\log(2k)-R_0/2\}.
\]
Indeed, split $e^{-|h|}$ into factors with exponents $1/2,1/4,1/4$, use the first to extract $e^{-R_0/2}$, use $\sup_{s\ge0}e^{-s/4}(1+s)^{2pk}\le(C_pk)^{2pk}$ on the second and sum the third.

Take $k_0=\lceil16D\rceil$ and $M_0\ge k_0$. The Bernoulli representation gives $\E 2^k\le e^{d_n}$ by multiplying the factors $1+\mathbb P(B_i=1)$ for the Bernoulli summands $B_i$. Since $k\le 2^{k/2}$ for $k\ge4$, larger samples cost at most
\[
 \E[k\ind_{\{k>k_0\}}]\le 2^{-k_0/2}e^{d_n}\le1/16
\]
in the expected tail. For $1\le k\le k_0$ choose $C_p$ in $R_0$ so the last exponential is at most $1/8$. The bound is uniform in $M_0$. The truncated synthesis operators converge in Hilbert--Schmidt norm by summability, hence their coefficient covariances converge in trace norm after zero padding. Each diagonal leverage converges and Fatou's lemma proves the assertion.
\end{proof}

\subsection{From the real cube to a fixed derivative order}

Write $l=p+1$, $\xi=(1,x)$, and choose a fixed $\delta>0$ so that $\delta l\le L$ and $4\delta l\sqrt e<1/4$. Define
\[
 G(z)=\int y(x)\tanh(\delta z\cdot\xi)\,\ud P(x),\qquad g_v(s)=G(sv).
\]
The dot product in a complex argument is bilinear. Throughout, $v$ in $g_v$ is real with $\nm v_2\le1$.

\begin{lemma}\label{l:diff}
For every $0\le j\le p$,
\begin{equation}\label{eq:diff}
 \sup_{|s|\le1,\ s\in\R}|g_v^{(j)}(s)|\le C D^C F(y)
\end{equation}
uniformly over such $v$.
\end{lemma}

\begin{proof}
On the real cube $|G|\le m(y)$. On the complex polydisc of radius four, $|G|\le N_1(y)$. To see the second bound, the series of $\tanh z$ has coefficients $(-1)^j c_j$ at powers $2j+1$, with $c_0=1$ and
\[
 (2j+1)c_j=\sum_{i=0}^{j-1}c_i c_{j-1-i}.
\]
This follows from $\tanh'=1-\tanh^2$ and gives $3^{-j}\le c_j\le1$ by induction. Expand in $\xi$ and use \eqref{eq:mon}. The absolute contribution at degree $k$ is bounded by $(4\delta l\sqrt e)^k N_1(y)$, summable over $k\ge1$ with sum at most $N_1(y)$.

Fix $0<\rho<1$. Every complex $z_j$ of modulus at most $\rho$ has the form $\cos(\theta_j-i r_j)$ with $\theta_j,r_j$ real and $|r_j|\le\rho$. Indeed the reciprocal roots of $w+w^{-1}=2z_j$ give such a representation, and $|\cos(\theta-i r)|^2=\cos^2\theta+\sinh^2 r$. Apply the three-lines theorem to
\[
 \zeta\longmapsto G\big((\cos(\theta_j-i r_j\zeta))_{1\le j\le l}\big),
 \qquad 0\le\operatorname{Re}\zeta\le(\log4)/\rho .
\]
The left boundary is real in the row cube, and all arguments in the strip have modulus at most $\cosh(\log4)=17/8$. At $\zeta=1$ this gives $|G(z)|\le m(y)^{1-\alpha} N_1(y)^\alpha$, $\alpha=\rho/\log4$, with zero bounds obtained by a limit.

For any $h\in\mathbb N_0^p$, take $e(h)\in\{0,1\}$ making $|h|+e(h)$ odd. The Taylor coefficient of $G$ at index $(e(h),h)$ has magnitude at least $(\delta/\sqrt3)^{|h|+1}|\ang{y,x^h}|$ by the coefficient recurrence and the multinomial expansion. Cauchy's estimate on radius $\rho$ and summation with $b=2\log(2\sqrt3/(\delta\rho))$ give
\begin{equation}\label{eq:interpol}
 N_b(y)\le C\, m(y)^{1-\alpha} N_1(y)^\alpha .
\end{equation}
For the reverse bound at the scale of the experiment, Cauchy--Schwarz with $K_1+n^{-1}I$ gives
\[
 |\ang{y,J_1e_h}|^2\le \ell_h\big(N_1(y)^2+\nm y_{L^2(P)}^2/n\big),
\]
because $J_1^*(K_1+n^{-1}I)^{-1}J_1=H$. If $N_1(y)\ge\nm y_{L^2(P)}/\sqrt n$, Lemma~\ref{l:tail} puts at least half of the squared moment sum through degree $R_0$. Thus $N_b(y)\ge2^{-1/2}e^{-(b-1)R_0/2}N_1(y)$. Substitution in \eqref{eq:interpol}, and using the floor directly in the other case, proves
\[
 N_1(y)\le e^{C R_0} F(y).
\]

Finally truncate the Taylor series of $g_v$ at $J=\lceil C' R_0\rceil$. On $[-1,1]$ the tail and all derivatives through order $p$ are bounded by $C_p(J+1)^p4^{-J}e^{CR_0}F(y)$ from the radius-four bound. Choosing $C'$ large makes this at most $C F(y)$. The polynomial itself has real sup norm at most $C F(y)$ since $|g_v|\le m(y)$ there. Repeated Markov polynomial inequalities cost at most $J^{2p}$ for the indicated derivatives. Since $R_0=\lceil C_p D^4\rceil$, this proves \eqref{eq:diff}.
\end{proof}
\section{Recovering a monomial system from real rows}\label{sec:recover}

We next convert the derivative estimate into a lower bound on $m(y)$ on a large subspace. All complex functions and derivatives below occur only in testing the support function of the real row family.

\subsection{Rational functions}

Put $\nu=p=l-1$ and choose a small fixed $\kappa>0$ with $\pi\kappa/2\le\delta$. We may decrease $\kappa$ depending on $p$ throughout this section. For real $v\in\R^l$ with $\nm v_2\le1$ we claim
\begin{equation}\label{eq:rational}
 \left|\ang{y,\operatorname{Im}(1-i\kappa v\cdot\xi)^{-\nu}}\right|
 \le C D^C F(y).
\end{equation}
Logarithmic differentiation of the product for $\cosh$ \cite{ajdlmf} gives, for $\psi(z)=z/(1+z^2)$,
\[
 \tanh(\pi z/2)=\frac4\pi\sum_{j\ge1,\ j\ {\rm odd}}\frac1j\psi(z/j).
\]
Consequently for small real $z$,
\begin{equation}\label{eq:inversion}
 \psi(z)=\frac\pi4\sum_{j\ge1,\ j\ {\rm odd}}\frac{\mu(j)}j
                       \tanh\!\left(\frac{\pi z}{2j}\right).
\end{equation}
Here $\mu$ is the arithmetic M\"obius function, zero on multiples of squares of primes and $(-1)^k$ on products of $k$ distinct primes. Substitution proves the identity by $\sum_{d\mid j}\mu(d)=\ind_{\{j=1\}}$. The double sum converges absolutely by $|\psi(z/(jm))|\le |z|/(jm)$ for real $z$.

Put $z=\kappa v\cdot\xi$, replace $z$ by $sz$ and integrate \eqref{eq:inversion} against $y$. The response of the $j$th tanh is $g_v(\pi\kappa s/(2\delta j))$. For $|s|\le1$ this and all its derivatives through order $\nu-1$ are bounded by $C D^C F(y)/j$. At order zero use $g_v(0)=0$ and the first derivative in Lemma~\ref{l:diff}. At positive orders use the chain rule. The extra $1/j$ in \eqref{eq:inversion} gives absolute uniform summability. Apply
\[
 \frac1{(\nu-1)!}\prod_{r=1}^{\nu-1}(s\partial_s+r)
\]
at $s=1$, with the empty product equal to one. This multiplies the coefficient of $s^k$ by $\binom{\nu+k-1}{k}$, taking the series of $\psi(sz)$ to the imaginary part of $(1-isz)^{-\nu}$. The endpoint derivatives can be taken from the left. This proves \eqref{eq:rational}.

\subsection{Harmonic polynomials in auxiliary coordinates}

Embed $\xi$ into $\xi'=(\xi,0)\in\R^{2l}$. For $h\in\mathbb N_0^l$ let
\[
 P_h(v)=\prod_{j=1}^l(v_j+i v_{j+l})^{h_j},\qquad k=|h|.
\]
This polynomial is homogeneous of degree $k$, harmonic by cancellation of the two second derivatives in each pair, and bounded by one in modulus on the real unit sphere. With normalized surface measure $\omega$ there,
\begin{equation}\label{eq:poisson}
 \int P_h(v)(1-2z\cdot v+z\cdot z)^{-\nu}\,\ud\omega(v)
 =\frac{\nu}{\nu+k}P_h(z).
\end{equation}
For real $\nm z_2<1$, applying $1+\nu^{-1}z\cdot\nabla_z$ to the kernel gives
$(1-|z|^2)(1-2z\cdot v+|z|^2)^{-\nu-1}$, the Poisson kernel for dimension $2l$. It reproduces $P_h$ by harmonicity \cite{ajhft}. Comparing homogeneous Taylor terms gives \eqref{eq:poisson}. The power series also prove the identity for small complex $z$ with the bilinear dot product.

Define
\[
 a(x)=\frac{1}{1+\sqrt{1+\kappa^2(1+\nm x_2^2)}},\qquad
 u(x)=a(x)x,\qquad z=i\kappa a(x)\xi'.
\]
For sufficiently small $\kappa$ all such $z$ lie in the common domain of convergence. Since $1+z\cdot z=2a(x)$, the denominator in \eqref{eq:poisson} before exponentiation is $2a(x)(1-i\kappa \xi'\cdot v)$. Take $k$ odd. The real part of $(1-i\kappa \xi'\cdot v)^{-\nu}$ is even in $v$ and integrates to zero against $P_h$. Thus after multiplying \eqref{eq:poisson} by $(2a(x))^\nu$ only the imaginary part is needed on the left. On the right, choose $h=(e,h')$ with $h'\in\mathbb N_0^p$ and $e\in\{0,1\}$ making $k$ odd. Then
\[
 (2a)^\nu P_h(z)=(i\kappa)^k W_e u^{h'},\qquad W_e=(2a)^\nu a^e.
\]
Integrate both sides against $y$. Fubini applies by boundedness of the kernels and $\nm y_1<\infty$. The first $l$ coordinates of a unit vector in $\R^{2l}$ lie in the real unit ball in $\R^l$, so \eqref{eq:rational} gives
\[
 |\ang{y,W_e u^{h'}}|
 \le C(1+|h'|)\kappa^{-(1+|h'|)} D^C F(y).
\]
No additional input coordinates are used by any row.

\subsection{Changing coordinates without losing dimension}

Let $K_b^u$ be the operator on $L^2(P)$ with kernel $k_b(u(x),u(x'))$, and let superscripts $\mathrm{odd}$ and $\mathrm{even}$ restrict its monomial expansion to those total degrees. For sufficiently large fixed $b$, squaring the last estimate and summing with weights $e^{-b|h'|}$ gives
\begin{align}
 K_*&= W_0K_b^{u,\mathrm{odd}}W_0+W_1K_b^{u,\mathrm{even}}W_1,\notag\\
 \ang{y,K_*y}^{1/2}&\le C D^{C_*} F(y) .\label{eq:star}
\end{align}
Each $W_e$ acts by multiplication and is bounded above and away from zero.

\begin{lemma}\label{l:subspace}
For all sufficiently large $d_n$ there is a subspace $E\subset L^2(P)$ of dimension at least $c d_n$ on which
\begin{equation}\label{eq:large}
 m(y)\ge D^3\nm y_{L^2(P)}/\sqrt n .
\end{equation}
\end{lemma}

\begin{proof}
The inverse coordinate map extends analytically to $|u_j|\le4$. Indeed $2a=1-\kappa^2a^2-\kappa^2\sum_j u_j^2$ gives
\[
 a=\frac{1-\kappa^2\sum_j u_j^2}{1+\sqrt{1+\kappa^2-\kappa^4\sum_j u_j^2}},
 \qquad x_j=u_j/a .
\]
Choose $\kappa$ sufficiently small in terms of $p$ so that the square root extends from the positive branch and $a$ stays away from zero on this polydisc. If $M$ bounds the inverse coordinates, the Taylor coefficient of $x(u)^h$ at index $j$ is at most $M^{|h|}4^{-|j|}$ in modulus. Thus \eqref{eq:mon} in $u$ and geometric summation give
\[
 |\ang{y,x^h}|\le C M^{|h|}\ang{y,K_1^u y}^{1/2},\qquad
 K_{b'}\preceq C K_1^u\quad\text{for }e^{-b'}M^2<1 .
\]
The map $x\mapsto u$ is injective with continuous inverse on its image. Passing to its pushforward preserves the spectra and needs no density assumption. By \eqref{eq:sc} in both coordinate systems, operator monotonicity and scalar rescaling,
$\tr t K_b^u(I+t K_b^u)^{-1}\ge c D_1(t)$.

Now fix $r>2(C_*+3)$ and take $t=n/D^r$. By \eqref{eq:pay}, \eqref{eq:slope} and the eigenvalue count following \eqref{eq:pay}, at least $c d_n$ eigenvalues of $K_b^u$ are at least $1/t$ when $d_n$ is large enough. The count for the sum of two positive operators at $1/t$ is at most the sum of their counts at $1/(2t)$, by intersecting their subspaces of strictly smaller eigenvalues. Hence one parity has at least $c d_n/2$ eigenvalues at least $1/(2t)$. If $F_0$ is the associated subspace and $W_e\ge c'I$ the corresponding multiplier, then on $W_e^{-1}F_0$ the multiplied operator has Rayleigh quotients at least $(c')^2/(2t)$. The other summand of $K_*$ is positive. On this subspace \eqref{eq:star} yields
\[
 m(y)\ge (c''D^{r/2-C_*}-1)\nm y_{L^2(P)}/\sqrt n .
\]
Taking the threshold for $d_n$ sufficiently large proves \eqref{eq:large}.
\end{proof}
\section{A single dictionary and a family of label laws}\label{sec:lower}

\begin{proof}[Lower bounds in Theorems~\ref{t:main} and \ref{t:dict}]
First take $d_n$ above the threshold in Lemma~\ref{l:subspace}. Choose
$k=\min\{w,\lfloor c d_n\rfloor\}$, allowing $w=\infty$ and reducing $c$ to at most one. Increase the fixed threshold so $k\ge1$ and $k\gtrsim\min(w,d_n)$. Project the legal rows onto an orthonormal basis of any $k$-dimensional subspace of $E$, identifying the projections with vectors in $\R^k$. This is a compact set by continuity on the compact row parameter domain. Its absolutely convex hull contains the Euclidean ball of radius $D^3/\sqrt n$ by \eqref{eq:large} and finite-dimensional separation.

Take $k$ projected columns maximizing the absolute determinant of their matrix $M$. It is positive since the hull contains a ball. Replacing one column by any projected atom cannot increase the absolute determinant. By Cramer's rule $\nm{M^{-1}v}_\infty\le1$ for all projected atoms $v$, hence throughout their absolutely convex hull. Applying this to the ball gives
\[
 \nm{M^{-1}}_{2\to 2}\le\sqrt{kn}/D^3 .
\]
Let $V$ send a readout vector to the linear combination of the same $k$ \emph{unprojected} rows in $L^2(P)$. Then $\nm{Va}_{L^2(P)}\ge\nm{Ma}_2$ and
\[
 \nm a_1\le\sqrt k\,\nm a_2\le(k\sqrt n/D^3)\nm{Va}_{L^2(P)} .
\]
Consequently every member of this actual span of norm at most $AD^3/(k\sqrt n)$ is a legal logit on one dictionary $U$. In particular no uncontrolled projection residual enters the statistical comparison below.

Let $f_1,\ldots,f_k$ be an orthonormal basis of the actual span. For $\theta\in\{-1,1\}^k$ use the logits
\[
 g_\theta=\frac{\eps}{\sqrt n}\sum_{j=1}^k\theta_j f_j .
\]
Fix $0<\eps\le\min\{1,A,A\tanh L\}$. These logits are legal since $\eps k^{3/2}\le AD^3$. Under alternative $\theta$ the true mean is $\sigma\circ g_\theta$. For logits $u,v$ the Bernoulli divergence equals
\[
 \kl(\sigma(u)\Vert\sigma(v))=
 h(v)-h(u)-h'(u)(v-u),\qquad h(u)=\log(1+e^u).
\]
Since $h''\le1/4$, neighboring sign vectors have training divergence at most
$n\nm{g_\theta-g_{\theta'}}_{L^2(P)}^2/8=\eps^2/2$. Here the common marginal and independence give the factor $n$. Pinsker's inequality bounds total variation by $\eps/2$.

In the realizable experiment the conditional mean lies in $[\sigma(-A),\sigma(A)]$ because each alternative is a bounded network logit. The resulting lower bound also holds for the agnostic risk by inclusion. Under all these alternatives, clipping the predicted probability to $[\sigma(-A),\sigma(A)]$ cannot increase conditional expected loss, by monotonicity of divergence away from its minimizer. Write $\widehat g_S$ for the clipped logit. Since $h''\ge \sigma'(A)$ on this bounded logit interval, the original expected excess is at least
\[
 \tfrac12\sigma'(A)\,\E_{S\mid\theta}\nm{\widehat g_S-g_\theta}_{L^2(P)}^2 .
\]
For each sample decode a sign from each $\ang{\widehat g_S,f_j}$, resolving ties deterministically. This decoder can use $P$, which is fixed throughout the family. Each wrong sign costs at least $\eps^2/n$ in squared error by orthogonality. Under the uniform prior on $\theta$, pairing neighbors for coordinate $j$ gives average probability of error at least $(1-\eps/2)/2$, since the sum of the two testing errors is at least one minus total variation. Hence some member of the same dictionary has expected excess at least
\[
 \frac{\sigma'(A)\eps^2(1-\eps/2)}4\,\frac{k}{n}.
\]
The comparator infimum equals the true conditional entropy under each such law.

Below the fixed threshold for $d_n$, a single constant row $\tanh L$ realizes the two logits $\pm\eps/\sqrt n$. The preceding two-point argument gives $c/n$ and absorbs the entire bounded range of $d_n$ into the constants. All thresholds are independent of $P,n,w$. These realizable alternatives belong to every corresponding larger class, and the same laws are allowed in the agnostic problem. Together with Section~\ref{sec:upper} this proves the two theorems.
\end{proof}

\subsection{Finite checks and limits of interpretation}

We checked the identities separately from the asymptotic comparison. On 108 finite marginal and scale choices in dimensions one through three, the errors of centered differences for the two trace derivatives were below $5.5\cdot10^{-7}$ after division by the larger of one and the absolute derivative. Enumerating 384 determinantal subsets on finite supports in dimensions one and two gave maximum absolute leverage discrepancy below $6.6\cdot10^{-14}$. With odd divisors through $32$, $1024$ and $8192$, maximum absolute errors in the rational reconstruction for $\nu=1,2,3$ were respectively $1.36\cdot10^{-4}$, $1.99\cdot10^{-6}$ and $2.95\cdot10^{-7}$, rounded. Paired-circle quadrature of the harmonic identity for $p=1,2$ and odd orders one and three gave maximum error below $3.3\cdot10^{-8}$ with four radial nodes per stick and ten angular nodes per circle. These are floating-point diagnostics, with a finite set of arguments.

For a direct risk check we summed over all histograms of two inputs $\pm c$ and two labels. The estimator used the kernel $k_1$ on a ball of radius one with the sum-loss penalty of Section~\ref{sec:upper}. For $A=.75$, $L=.5$ the ball contains the shallow class in dimension one. Indeed expanding the series of each row bounds the weighted absolute coefficient sum by $\tan(\sqrt e L)$, using the positive coefficients of $\tan$ and $|b|+\sqrt e|v|\le\sqrt e L$. Thus $A\tan(\sqrt e L)<1$. The realizable logit was $.75\tanh(.5x)$. We also used deterministic labels $\ind_{\{x>0\}}$ at equal masses. The same logit minimizes shallow risk in that case since $f(c)-f(-c)\le 2A\tanh(Lc)$, by maximizing the difference of each tanh row at zero bias. Convexity applied to the two signed margins gives the claim.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$c$ & $P\{c\}$ & $d_{31}/31$ & Realizable excess & Deterministic excess\\
\midrule
$1$   & $.50$ & $.06137$ & $.02233$ & $-.11075$\\
$1$   & $.03$ & $.04885$ & $.01519$ & \textemdash\\
$.04$ & $.50$ & $.03183$ & $.01303$ & $.01596$\\
$.04$ & $.03$ & $.03132$ & $.01300$ & \textemdash\\
\bottomrule
\end{tabular}
\end{center}

For $n=3,7,15,31$ the maximum discrepancy between expected deleted loss and independently summed population loss was below $4.4\cdot10^{-15}$, with optimization residual below $2.4\cdot10^{-11}$. The negative entry reflects an estimator allowed outside the shallow class. The dimension controls the minimax order over conditional laws. An individual trained network can perform differently. The bounds do not assert practical constants or convergence of training in the neural parameterization.

As a check on Proposition~\ref{p:observe}, for $P\{.83\}=1/n$ and $P\{-1\}=1-1/n$ at $n=4096$, binomial summation gave $d_n=1.49183$, $\E\widehat d_n=1.36300$ and probability $.36783$ of missing the rare site, rounded. For Proposition~\ref{p:stream}, a separate one-dimensional calculation with 257 observations, degree 12 features and degree 20 sigmoid expansions in four cells gave maximum absolute gradient discrepancy below $6.6\cdot10^{-14}$ against direct summation on one uniform and one tightly clustered sample over 150 steps each. This checks the finite polynomial calculation only.

\end{document}